\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Divergent logarithmic corrections and two-generator ideals in H-infinity},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Mathematics},
  pdfkeywords={Hardy spaces, analytic ideals, logarithmic threshold}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Logarithmic corrections and analytic ideals]{Divergent logarithmic corrections and two-generator ideals in $H^\infty$}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.78\linespacing\@plus0.25\linespacing\@minus0.12\linespacing}%
  {0.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}

\newcommand{\C}{\mathbb C}

\newcommand{\D}{\mathbb D}

\begin{document}
\begin{abstract}
We prove the converse in Treil's Conjecture~4.1: for every bounded nonnegative nonincreasing \(\psi\) with \(\int_0^\infty\psi=\infty\), two bounded analytic generators \(F_1,F_2\) and a target \(\tau\) satisfy \(\|F\|_\infty\le1\) and \(|\tau|\le\|F\|^2\psi(\log\|F\|^{-2})\) but admit no bounded analytic ideal representation of \(\tau\). Together with Treil's sufficient condition, this gives the exact universal scalar logarithmic threshold in the monotone class; we also obtain uniform radial-row factorization, sharp independent-output growth and an infinite-output obstruction in the stated structured settings.
\end{abstract}
\maketitle

\section{The threshold and the two-generator theorem}
Write $H^\infty=H^\infty(\D)$ and $\|F(z)\|=(|F_1(z)|^2+|F_2(z)|^2)^{1/2}$. For a bounded nonnegative nonincreasing function $\psi$ define
\[
 \Phi(s)=s^2\psi(\log s^{-2})\quad(0<s\le1),\qquad\Phi(0)=0.
\]
This function is nondecreasing: both $s^2$ and $\psi(\log s^{-2})$ are nonnegative and nondecreasing in $s$.

\begin{theorem}\label{thm:main}
If $\int_0^\infty\psi(t)\,dt=\infty$, there are $F_1,F_2,\tau\in H^\infty$ such that
\begin{equation}\label{eq:main}
 \|F\|_\infty\le1,\qquad |\tau(z)|\le\Phi(\|F(z)\|)\quad(z\in\D),
\end{equation}
but no $g_1,g_2\in H^\infty$ satisfy $F_1g_1+F_2g_2=\tau$. The generators have no common zero in $\D$.
\end{theorem}

Treil~\cite[Theorem~0.1]{Treil07} proved the universal sufficient condition when $\int\psi<\infty$ and formulated the converse in \cite[Conjecture~4.1]{Treil07}. Theorem~\ref{thm:main} establishes that converse with two generators. The earlier quadratic counterexample, residue method, and distant half-plane product localization are due to Treil~\cite{Treil02}. Here a variable target accumulates the entire divergent logarithmic profile for a single analytic pair. Sections~\ref{sec:radial}--\ref{sec:matrix} treat structured radial-norm rows and independent output blocks, rather than arbitrary operator-valued data.

Divergence implies $\psi(t)>0$ at every finite $t$: if it vanished at one point, monotonicity would make the tail zero and boundedness would make the preceding integral finite. This positivity permits every finite accuracy choice below even when $\psi$ has abrupt downward jumps.

\section{Finite alternating templates}
Fix $L=100$ and an odd integer $N\ge3$. Choose an integer $R\ge100$, to be increased below, and set
\[
 n_i=LR^{N-1-i}\ (0\le i<N),\qquad n_N=0,\qquad
 c_i=e^{-Li/2},\quad T_i(z)=c_i z^{n_i}.
\]
Let
\[
 p_1=\sum_{i\text{ even}}T_i,\quad p_2=\sum_{i\text{ odd}}T_i,
 \quad A_j=p_j(1),\quad P_j=p_j/A_j,\quad F^{(N)}=(P_1,P_2)/\sqrt2.
\]
Positive coefficients give $P_j(1)=1$, $\|P_j\|_\infty\le1$, and
\begin{equation}\label{eq:normalization}
 1\le A_1<(1-e^{-L})^{-1}<2,\qquad
 e^{-L/2}\le A_2<2e^{-L/2},\qquad\|F^{(N)}\|_\infty\le1.
\end{equation}
For selected even $i=2,4,\ldots,N-1$ put
\[
 b_i=\psi((i+3)L),\qquad b_*=\psi((N+3)L)>0,
 \qquad\sigma_N=N\exp((N-R+1)L/2).
\]
Choose $R$ so large that
\begin{equation}\label{eq:R}
 \sigma_N\le10^{-6}e^{-L/2}\frac{b_*}{1+\psi(0)}.
\end{equation}
The frequency gaps depend on the finite weight profile, without a regularity assumption on $\psi$.

For $t=-\log|z|$ define
\[
 x_i=\frac{L}{2(n_i-n_{i+1})}\ (0\le i<N),\qquad x_{-1}=0,\quad x_N=\infty.
\]
For $i<N-1$ the gap $n_i-n_{i+1}=L(R-1)R^{N-2-i}$ decreases by the factor $R$ at each step; at the last step the gap is $n_{N-1}-n_N=L$, smaller than the preceding $L(R-1)$. Since $x_i$ is inversely proportional to the gap, the crossing times strictly increase. On the cell $x_{j-1}\le t\le x_j$, the monomial $T_j$ has maximum modulus: each adjacent ratio is
$|T_i/T_{i+1}|=\exp(L/2-(n_i-n_{i+1})t)$, For $i<j$, all crossings $x_i,\ldots,x_{j-1}$ lie below $t$, so every adjacent ratio along that list is at most one and $|T_i/T_j|=\prod_{\ell=i}^{j-1}|T_\ell/T_{\ell+1}|\le1$. For $i>j$, $t\le x_j\le\cdots\le x_{i-1}$ makes the reversed adjacent ratios at most one, so $|T_i/T_j|\le1$ as well.

On cell $j$, for $i\le j-2$,
\begin{align*}
 \log|T_i/T_j|
 &=(j-i)L/2-(n_i-n_j)t\\
 &\le NL/2-\frac{(n_i-n_j)L}{2(n_{j-1}-n_j)}
 \le(N-R+1)L/2.
\end{align*}
Therefore
\begin{equation}\label{eq:old}
 \sum_{i\le j-2}|T_i/T_j|\le\sigma_N.
\end{equation}
For $j<N$ and $i=j+q$, $q\ge2$, use $n_jx_j\le0.51L$ to obtain
\begin{equation}\label{eq:future}
 |T_{j+q}/T_j|\le\exp(-qL/2+0.51L).
\end{equation}
The geometric sum is
\[
 \sum_{q\ge2}\exp(-qL/2+0.51L)
 =\frac{e^{-0.49L}}{1-e^{-L/2}}<10^{-5}\qquad(L=100).
\]
Both the old and future estimates concern absolute values, independent of the argument of $z$. Adjacent indices lie in the other parity coordinate, and their ratios are at most one. Thus, throughout each cell,
\begin{equation}\label{eq:dominance}
 \sum_i|T_i|\le4|T_j|,\qquad
 |p_{\operatorname{par}(j)}|\ge0.99|T_j|,\qquad
 \frac{\|F^{(N)}\|}{2}\ge\frac{|T_j|}{6}.
\end{equation}
Here $\operatorname{par}(j)=1$ for even $j$ and $2$ for odd $j$. The last inequality follows from~\eqref{eq:normalization} and $0.99/(4\sqrt2)>1/6$. At $z=0$, the surviving constant is $T_N$ in $p_2$, so the same conclusion is direct. In particular the two polynomials have no common zero on the closed disk, and
\begin{equation}\label{eq:floor}
 \mu_N=\min_{|z|\le1}\|F^{(N)}(z)\|>0.
\end{equation}

\section{A variable target with pointwise slack}
Define the polynomial
\begin{equation}\label{eq:target}
 Q(z)=\sum_{\substack{2\le i\le N-1\\i\text{ even}}}
 b_i\frac{T_i(z)T_{i+1}(z)}{z},\qquad\tau_N=10^{-4}Q.
\end{equation}
Every exponent $n_i+n_{i+1}-1$ is at least $L-1$, so $Q(0)=0$.
\begin{lemma}\label{lem:gate}
On the entire closed disk,
\begin{equation}\label{eq:gate}
 |\tau_N(z)|\le\frac14\Phi\left(\frac{\|F^{(N)}(z)\|}{2}\right).
\end{equation}
\end{lemma}
\begin{proof}
On cell $j$ put $s=\|F^{(N)}\|/2$, $u=\log s^{-2}$. Equation~\eqref{eq:dominance} gives
\begin{equation}\label{eq:height}
 u\le Lj+2n_jt+2\log6\le(j+2)L.
\end{equation}
For $j<N$ use $n_jt\le0.51L$; for $j=N$ use $n_N=0$. If a selected index $i\ge j-1$, then $(i+3)L\ge(j+2)L\ge u$, hence $b_i\le\psi(u)$. Older weights are at most $\psi(0)$, while $b_*\le\psi(u)$ by~\eqref{eq:height}.

For $j<N$, $t\le x_{N-1}=1/2$, so $|z|^{-1}<2$. The recent and future terms satisfy
\[
 \sum_{i\ge j-1}b_i|T_iT_{i+1}|/|z|
 \le2\psi(u)\left(\sum_i|T_i|\right)^2
 \le32|T_j|^2\psi(u).
\]
For the older terms, dominance,~\eqref{eq:old} and~\eqref{eq:R} give
\[
 \sum_{i\le j-2}b_i|T_iT_{i+1}|/|z|
 \le2\psi(0)\sigma_N|T_j|^2
 \le b_*|T_j|^2\le\psi(u)|T_j|^2.
\]
For the last cell $j=N$, each quotient
$|T_iT_{i+1}|/(|z||T_N|^2)$ decreases with $t\ge x_{N-1}$, since its exponent is positive. Estimate those quotients at $x_{N-1}$ by the same bounds, comparing the weights with the value $\psi(u)$ at the actual point using~\eqref{eq:height}. Thus $|Q|\le33|T_j|^2\psi(u)$ on every cell. Finally
\[
 \tfrac14s^2\psi(u)\ge|T_j|^2\psi(u)/144,
 \qquad33\cdot10^{-4}<1/144.
\]
The center is direct from $Q(0)=0$. Only pointwise monotonicity of $\psi$ has been used.
\end{proof}

\section{Signed residues on every selected ring}
For each selected even $j$ put
\[
 y_j=\frac{L}{n_{j-1}-n_{j+1}},\quad t_j^-=\tfrac34y_j,\quad t_j^+=\tfrac54y_j,
\]
and let $\Gamma_j^{\rm out}$ and $\Gamma_j^{\rm in}$ be the positively oriented circles of radii $e^{-t_j^-}$ and $e^{-t_j^+}$. Their annulus lies strictly inside cell $j$, because
\[
 \frac{t_j^-}{x_{j-1}}\ge\tfrac32(1-1/R)>1,\qquad
 \frac{t_j^+}{x_j}\le\frac{5}{2(R-1)}<1.
\]
These ratio estimates follow from
\[
 \frac{t_j^-}{x_{j-1}}=\frac{3(n_{j-1}-n_j)}{2(n_{j-1}-n_{j+1})},
 \qquad
 \frac{t_j^+}{x_j}=\frac{5(n_j-n_{j+1})}{2(n_{j-1}-n_{j+1})},
\]
where $n_j/n_{j-1}=1/R$ and $0\le n_{j+1}\le n_j$. The first is at least $(3/2)(1-1/R)$ and the second at most $5/[2(R-1)]$. Therefore the annuli lie in pairwise disjoint cell interiors, and $p_1$ is nonzero throughout each by~\eqref{eq:dominance}.

On the outer circle choose $S=T_{j-1}$, and on the inner choose $S=T_{j+1}$. The exact ratio
\[
 |T_{j+1}/T_{j-1}|=\exp(-L+(n_{j-1}-n_{j+1})t)
\]
is respectively $e^{-L/4}$ and $e^{L/4}$. On both circles $|S/T_j|\ge e^{-L/2}$. Equations~\eqref{eq:old}--\eqref{eq:future} therefore give uniform complex estimates
\begin{equation}\label{eq:ringapprox}
 p_1=T_j(1+e_1),\qquad p_2=S(1+e_2),\qquad |e_1|,|e_2|\le0.01.
\end{equation}
For $p_2$ the competing adjacent term costs $e^{-L/4}$, the old terms cost $e^{L/2}\sigma_N$, and later odd terms cost at most $e^{-0.49L}/(1-e^{-L/2})$. Their sum is below $0.01$. These bounds hold for every angular phase.

For the nonprincipal terms in~\eqref{eq:target}, the older ones satisfy
\[
 \sum_{i\le j-2}b_i\left|\frac{T_iT_{i+1}}{T_jS}\right|
 \le\psi(0)e^{L/2}\sigma_N\le10^{-6}b_j.
\]
The future selected terms satisfy, with $q=i-j\ge2$,
\[
 \sum_{i\ge j+2}b_i\left|\frac{T_iT_{i+1}}{T_jS}\right|
 \le b_j\sum_{q\ge2}e^{-qL+1.02L}<10^{-6}b_j.
\]
Writing $d=(1+e_1)(1+e_2)$, the explicit inequalities are
\[
 |d|\ge(0.99)^2,qquad |d-1|\le2(0.01)+(0.01)^2=0.0201,
 \qquad |d^{-1}-1|\le0.0201/(0.99)^2<0.021.
\]
The denominator correction $d^{-1}$ has modulus less than $1.03$. Consequently
\begin{align}
 \left|\frac{z\tau_N}{p_1p_2}-10^{-4}b_j\right|
 &\le 0.03\cdot10^{-4}b_j&&\text{on }\Gamma_j^{\rm in},\notag\\
 \left|\frac{z\tau_N}{p_1p_2}\right|
 &\le 0.01\cdot10^{-4}b_j&&\text{on }\Gamma_j^{\rm out}.
 \label{eq:signed}
\end{align}
The inner main term is exactly a positive scalar after division by the two dominant monomials; this is not an assumption that monomial phases agree.

Let $I_j$ be the outer-minus-inner contour integral of $\tau_N/(p_1p_2)$ divided by $2\pi i$. For radius $r$, parametrization $z=r e^{i\theta}$ gives
\[
 \frac1{2\pi i}\int_{|z|=r}\frac{\tau_N(z)}{p_1(z)p_2(z)}dz
 =\frac1{2\pi}\int_0^{2\pi}\frac{z\tau_N(z)}{p_1(z)p_2(z)}d\theta.
\]
The real part of the inner integral is at least $0.97\cdot10^{-4}b_j$ and the real part of the outer one is at most $0.01\cdot10^{-4}b_j$, uniformly by \eqref{eq:signed}. Subtracting inner from outer leaves real part at most $-0.96\cdot10^{-4}b_j$, proving
\begin{equation}\label{eq:jump}
 -\Re I_j\ge 0.9\cdot10^{-4}b_j.
\end{equation}
Rouch\'e's theorem on the two circles in~\eqref{eq:ringapprox} counts respectively $n_{j-1}$ and $n_{j+1}$ zeros of $p_2$ inside them. Thus the annulus contains $n_{j-1}-n_{j+1}$ zeros, with multiplicity. Summing over even $j=2,4,\ldots,N-1$ gives $n_1-n_N=n_1$, exactly the degree of $p_2$. There are no unaccounted zeros whose residues could cancel this sum; $p_2(0)=c_N\ne0$. No simple-root assumption is used.

For the normalized functions let
\begin{equation}\label{eq:J}
 J_N=\sum_j\frac1{2\pi i}
 \left(\int_{\Gamma_j^{\rm out}}-\int_{\Gamma_j^{\rm in}}\right)
 \frac{\tau_N}{F^{(N)}_1F^{(N)}_2}\,dz.
\end{equation}
Since $J_N=2A_1A_2\sum_jI_j$, equations~\eqref{eq:normalization} and~\eqref{eq:jump} yield
\begin{equation}\label{eq:Jlower}
 |J_N|\ge-\Re J_N\ge1.8\cdot10^{-4}e^{-L/2}\sum_j b_j.
\end{equation}
At $|z|=1$, the first odd term dominates the later odd terms, so $|P_2|\ge1-2e^{-L}>0.99$. Choose $r_N<1$ larger than all outer ring radii, sufficiently close to one that
\begin{equation}\label{eq:outer}
 |F^{(N)}_2(z)|\ge1/2\quad(|z|=r_N).
\end{equation}
If $F^{(N)}_1G_1+F^{(N)}_2G_2=\tau_N$ with bounded analytic $G_j$, division gives
$\tau_N/(F^{(N)}_1F^{(N)}_2)=G_1/F^{(N)}_2+G_2/F^{(N)}_1$.
The second term is analytic throughout each ring, and the rings contain all zeros of the second generator. The residue theorem and~\eqref{eq:outer} give
\[
 J_N=\frac1{2\pi i}\int_{|z|=r_N}\frac{G_1}{F^{(N)}_2}\,dz,
 \qquad |J_N|\le2\|G_1\|_\infty.
\]
Monotonicity and $\int\psi=\infty$ imply $\sum_{\substack{j\ge2\\j\text{ even}}}\psi((j+3)L)=\infty$: convergence of this arithmetic-progression sum would bound the tail integral by intervals of length $2L$. Hence choose odd $N_k$ and then $R_k^{\rm freq}$ so that
\begin{equation}\label{eq:largeJ}
 |J_{N_k}|\ge100k.
\end{equation}
Each finite template has a positive floor~\eqref{eq:floor} and the fixed slack~\eqref{eq:gate}. The following step turns these unbounded finite witnesses into one failure of ideal membership.

\subsection{Quantitative finite template selection}
No integration approximation to \(\psi\) is needed. Put
\(q_N=\sum_{j=2,4,\ldots,N-1}b_j\). On each interval \([ (j+3)L,(j+5)L]\) monotonicity gives
\[
 \int_{(j+3)L}^{(j+5)L}\psi(t)\,dt
 \le 2L\,\psi((j+3)L)=2L b_j.
\]
These intervals, as even \(j\ge2\) increases, cover \([5L,\infty)\). Hence \(q_N\to\infty\) by the divergent integral hypothesis, including the possibility of arbitrarily abrupt jumps in \(\psi\). In particular one can first choose an odd \(N_k\) for which
\(1.8\cdot10^{-4}e^{-L/2}q_{N_k}\ge100k\).
With this \(N=N_k\) fixed, inequality~\eqref{eq:R} follows whenever the integer \(R\ge100\) satisfies
\[
 R\ge N+2+\frac2L\log\!\left(\frac{10^6N(1+\psi(0))}{b_*}\right).
\]
Indeed taking logarithms in~\eqref{eq:R} and collecting terms gives exactly this sufficient lower threshold. The finite polynomial pair thus obeys all the pointwise estimates for these choices, and its residue lower bound does not deteriorate with \(R\).

To express the actual contour argument without any approximation to roots, a meromorphic function \(g_1/F_2^{(N)}\) on the disk of radius \(r_N\) has poles only at zeros of \(F_2^{(N)}\). By the two Rouch\'e counts, these poles, irrespective of their multiplicities, belong to the disjoint selected annuli. Integrating around each annulus with its inner circle negatively oriented gives the sum of all local residues, whereas integration around the exterior circle gives the same sum by the residue theorem. The other quotient \(g_2/F_1^{(N)}\) is holomorphic throughout each annulus, so its integral around the oriented annulus boundary is zero. These facts prove the functional identity leading to \(2\|g_1\|_\infty\ge|J_N|\), not merely a lower bound on a norm of a particular selected formal solution.

\section{One global pair: two-way translation and contour stability}
Use the upper half-plane $\mathbb H=\{\zeta:\Im\zeta>0\}$ and maps
\[
 w(\zeta)=\frac{\zeta-i}{\zeta+i},\qquad\zeta(w)=i\frac{1+w}{1-w}.
\]
For the $k$th finite template suppress $N_k$ in the notation and set
$\widetilde P_{j,k}=P_{j,k}\circ w$ and $\widetilde\tau_k=\tau_k\circ w$.
The generators tend uniformly to one as $|\zeta|\to\infty$ within $\mathbb H$, since $P_{j,k}(1)=1$. The target need not decay, so put
\[
 h_k(\zeta)=\frac{B_k}{B_k-i\zeta},\qquad U_k=\widetilde\tau_k h_k.
\]
Here $|h_k|\le1$, $h_k\to0$ at infinity, and $h_k\to1$ uniformly on each compact as $B_k\to\infty$. Choose $B_k$ so that the residue functional of $U_k\circ\zeta$, with the original local denominator, differs from $J_k$ by less than one. This is possible because all finitely many contour denominators are bounded away from zero.

Choose $M_k$ containing the image of $|w|\le r_k$ and so large that, for $|\zeta|\ge M_k$ in $\mathbb H$,
\begin{equation}\label{eq:far}
 |\widetilde P_{j,k}(\zeta)-1|\le d_k=2^{-k-10},\qquad
 |U_k(\zeta)|\le d_k\Phi(1/2).
\end{equation}

The localization radii can be taken from explicit bounds. Since \(1-w(\zeta)=2i/(\zeta+i)\), on \(\mathbb H\) one has \(|\zeta+i|\ge|\zeta|\) and \(|w|\le1\). For any finite polynomial \(P(w)=\sum_n a_nw^n\) with \(P(1)=1\),
\[
 |P(w(\zeta))-1|\le |w(\zeta)-1|\sum_n n|a_n|
 \le \frac{2}{|\zeta|}\sum_n n|a_n|.
\]
This follows from the finite identity \(w^n-1=(w-1)\sum_{h=0}^{n-1}w^h\).
For the target factor \(h_k\),
\[
 |B_k-i\zeta|^2=(B_k+\Im\zeta)^2+(\Re\zeta)^2
   \ge \max(B_k^2,|\zeta|^2),\qquad
 |h_k-1|\le |\zeta|/B_k.
\]
The image of \(|w|\le r_k\) lies in \(|\zeta|\le (1+r_k)/(1-r_k)\). Thus on this compact set the bound on \(h_k-1\) ensures convergence uniformly, and the estimate \(|U_k(\zeta)|\le \|\tau_k\|_\infty B_k/|\zeta|\) controls the exterior. Taking \(M_k\) larger than the three finite quantities supplied by these estimates produces exactly~\eqref{eq:far}.

For each $k$ choose $0<\eta_k<0.01$ such that coordinatewise generator errors at most $4\eta_k$ and target error at most $\eta_k$ on $|w|\le r_k$ change its sum of ring integrals by less than one. To verify this continuity directly, let $m_k>0$ be the minimum of both local denominator moduli on the contours. For a contour with local denominator $f_1f_2$ and perturbed denominator $(f_1+e_1)(f_2+e_2)$, assume $|f_j|\ge m_k>0$, $|e_j|\le4\eta_k$, $|f_j|\le1$. Choose $4\eta_k<m_k/2$. Then
\[
 \left|\frac1{(f_1+e_1)(f_2+e_2)}-\frac1{f_1f_2}\right|
 \le\frac{4\eta_k(2+4\eta_k)}{(m_k/2)^2 m_k^2}.
\]
For a target change $e_0$ of modulus at most $\eta_k$, the integrand changes in modulus by at most
\[
 \frac{4\eta_k}{m_k^2}
 +\|U_k\|_\infty\frac{16\eta_k(2+4\eta_k)}{m_k^4}.
\]
Multiply by the total contour length divided by $2\pi$. The resulting bound tends to zero with $\eta_k$, proving the claimed stability. No continuity of $\psi$ or of roots is involved.

Inductively choose real translations $T_k\to+\infty$ with disjoint half-disks
\[
 D_k=\{\zeta\in\mathbb H:|\zeta-T_k|\le M_k\},\qquad T_k-M_k\ge k,
\]
such that, on every $D_k$, for each $\ell\ne k$,
\begin{align}
 |\widetilde P_{j,\ell}(\zeta-T_\ell)-1|
 &\le2^{-\ell-2}\eta_k,\notag\\
 |U_\ell(\zeta-T_\ell)|
 &\le2^{-\ell-4}\min\{\eta_k,\Phi(\mu_k/2)\}.
 \label{eq:twoway}
\end{align}
When placing $T_\ell$, there are finitely many previous disks. The new functions converge uniformly to their limiting constants on all old disks; every old function does so on the translated new disk, whose radius was already fixed. Taking $T_\ell$ sufficiently large enforces both directions of every constraint. This also proves feasibility for arbitrarily small positive values of $\Phi(\mu_k/2)$.

Define actual analytic functions on $\mathbb H$ by
\begin{equation}\label{eq:global}
 \mathcal F_j(\zeta)=\frac1{\sqrt2}\prod_{k\ge1}
 \widetilde P_{j,k}(\zeta-T_k),\qquad
 \mathcal T(\zeta)=\sum_{k\ge1}U_k(\zeta-T_k).
\end{equation}
For each compact, all sufficiently late disks miss it; the bounds~\eqref{eq:far} are summable there. The products and series converge locally uniformly. Each factor has modulus at most one, hence $\|\mathcal F\|\le1$.

Outside all $D_k$, each product has modulus at least $\prod_k(1-d_k)\ge1-\sum_kd_k>0.99$. Thus $\|\mathcal F\|\ge0.99$, while $|\mathcal T|\le\sum_kd_k\Phi(1/2)\le\Phi(\|\mathcal F\|)$.
Inside $D_k$, every foreign product still has modulus at least $0.99$, so
\[
 \|\mathcal F(\zeta)\|\ge0.99\|\widetilde F_k(\zeta-T_k)\|
 \ge\tfrac12\|\widetilde F_k(\zeta-T_k)\|.
\]
The local target contributes at most $\frac14\Phi(\|\widetilde F_k\|/2)$ by~\eqref{eq:gate}. By~\eqref{eq:twoway}, foreign targets sum to at most $\frac14\Phi(\mu_k/2)$, which is at most the same local allowance. Monotonicity therefore proves on the entire half-plane
\begin{equation}\label{eq:globalsize}
 |\mathcal T|\le\Phi(\|\mathcal F\|).
\end{equation}
In particular the target is bounded. There is no common zero: inside a disk the local pair is nonzero and foreign products have positive lower bounds; outside all disks both products have positive lower bounds.

Pull the global data back by $\zeta=T_k+\zeta(w)$, $|w|\le r_k$. The foreign products differ from one by at most
\[
 \exp\left(\sum_{\ell\ne k}2^{-\ell-2}\eta_k\right)-1\le\eta_k.
\]
The foreign target sum has norm at most $\eta_k$. The choices of $B_k$ and $\eta_k$ consequently keep the actual global sum of ring integrals within two of $J_k$. Foreign products are nonvanishing throughout this disk. The pulled-back second generator has exactly the same zeros and multiplicities as its local factor, and the first is nonzero on each whole annulus. On $|w|=r_k$ the second generator has modulus at least $0.99/2>1/3$.

If bounded analytic $g_j$ solved $\mathcal F_1g_1+\mathcal F_2g_2=\mathcal T$, apply the same residue theorem on this pulled-back disk. It gives
\[
 |J_k|-2\le\left|\frac1{2\pi i}\int_{|w|=r_k}
 \frac{g_1(T_k+\zeta(w))}{\mathcal F_2(T_k+\zeta(w))}\,dw\right|
 \le3\|g_1\|_\infty.
\]
Equation~\eqref{eq:largeJ} contradicts boundedness as $k\to\infty$. Composing the single triple~\eqref{eq:global} with a conformal map from $\D$ onto $\mathbb H$ proves Theorem~\ref{thm:main}. The same single pair supplies all residue obstructions.\hfill\qedsymbol

\section{A uniform quadratic bound for radial-norm rows}\label{sec:radial}
Radial norms force orthogonality of the row coefficients. The following theorem gives a uniform estimate within this class.
\begin{theorem}\label{thm:radial}
Let $F:\D\to E^*$ be an analytic row on a separable Hilbert space, with $\|F\|_\infty\le1$ and radial norm. Every analytic scalar $\tau$ with $|\tau|\le\|F\|^2$ has a bounded analytic solution $FG=\tau$ with $\|G\|_\infty\le20$. The power two is the least positive power permitting a uniform bound over all these rows.
\end{theorem}
\begin{proof}
We prove a diagonal operator estimate first. For summable nonnegative weights $w_j$ with $\sum w_j\le1$, put
\[
 A(r)=\sum_jw_jr^{2j},\quad s(n)=\sum_{j\le n}w_j,\quad D_se_n=s(n)e_n
\]
on $H^2$, $e_n=z^n$. If $|\tau(z)|\le A(|z|)$, we claim
\begin{equation}\label{eq:diagonal}
 M_\tau M_\tau^*\le400D_s.
\end{equation}
If the first nonzero weight has index $n_0$, Cauchy's coefficient estimate at $r\downarrow0$ makes $\tau$ vanish to order at least $2n_0$. Thus outputs vanish on every zero diagonal coordinate.

Let $P_n$ project to degrees at most $n$ and $R_re_j=r^je_j$. Analyticity gives the exact finite compression identity
\[
 P_nM_\tau P_n=R_r^{-1}P_nM_{\tau(r\cdot)}P_nR_r,
 \qquad\|P_nM_\tau\|\le r^{-n}A(r).
\]
For $n\ge1$ set $s=s(n)>0$, $a=s(\lfloor n/2\rfloor)$, $b=s(2n)$, $u=r^n$. Splitting the nonnegative weights at $n/2,n,2n$ yields both
\[
 A(r)\le a+su+u^2,\qquad A(r)\le s+bu^2+u^4.
\]
For $d(n)=\inf_r[r^{-n}A(r)]^2/s$, choose $u=\sqrt a$ in the first bound and $u=\min(s^{1/4},\sqrt{s/b})$ in the second. Limit choices cover $a=0$ or $u=1$. The first gives, after division by $u=\sqrt a$,
\[
 r^{-n}A(r)\le a/u+s+u=2\sqrt a+s,
 \qquad\frac{(2\sqrt a+s)^2}{s}\le9(a/s+s),
\]
since $(2v+w)^2\le5(v^2+w^2)\le9(v^2+w^2)$. If $a=0$, take $u\downarrow0$ and the same inequality follows by the limiting bound. In the second, if $b\le\sqrt s$, each term in $\sqrt s/u+bu/\sqrt s+u^3/\sqrt s$ is at most $s^{1/4}$; otherwise the first two are $\sqrt b$ and the last is at most $s^{1/4}$. Thus
\begin{equation}\label{eq:twobounds}
 d(n)\le9\{\min(a/s,b)+\sqrt s\}.
\end{equation}

Partition the positive-mass output degrees into consecutive layers
$J_m=\{n:2^{-m-1}<s(n)\le2^{-m}\}$. A finite nonempty layer has endpoint $n_m$ and mass $s_m=s(n_m)$; on that layer $s(n)>s_m/2$. Group these endpoints by the unique $k$ with
$2^{-k-1}<s(2n_m)\le2^{-k}$. Necessarily $k\le m$. The cases $m=k,k+1$ cost at most $2\cdot2^{-k}$ in the sum of $\min(a_m/s_m,b_m)$.
For the remaining group $m\ge k+2$, put
\[
 N_k=\min\{n:s(n)>2^{-k-1}\}.
\]
Then $N_k/2\le n_m<N_k$, so the group is finite. If $m_*$ is its largest index, then
$\lfloor n_m/2\rfloor<N_k/2\le n_{m_*}$, and $a_m\le2^{-m_*}$. Hence
\[
 \sum_{m\text{ in this group}}\min(a_m/s_m,b_m)
 \le\sum_{r\ge0}\min(2^{1-r},2^{-k})=(k+3)2^{-k}.
\]
For this geometric estimate, for $r=0,\ldots,k+1$ the minimum is $2^{-k}$, and for $r\ge k+2$ it is $2^{1-r}$. Thus
\[
 (k+2)2^{-k}+\sum_{r\ge k+2}2^{1-r}
 =(k+2)2^{-k}+2^{-k}=(k+3)2^{-k}.
\]
Adding the two exceptional indices for each $k$ gives $(k+5)2^{-k}$. Using $\sum_{k\ge0}2^{-k}=2$ and $\sum_{k\ge0}k2^{-k}=2$, obtained by differentiating the convergent geometric series, the sum is $2+10=12$. Also $\sum_m\sqrt{s_m}\le\sum_m2^{-m/2}<4$. Equation~\eqref{eq:twobounds} therefore gives
\[
 \sum_{m:n_m\ge1}d(n_m)\le144.
\]
For any one input $h\in H^2$ the finite layers cost
\[
 \sum_{n\in J_m}\frac{|(M_\tau h)_n|^2}{s(n)}
 \le\frac2{s_m}\|P_{n_m}M_\tau h\|^2
 \le2d(n_m)\|h\|^2.
\]
The possible degree-zero layer costs at most $\|h\|^2$. There is at most one unbounded layer; its cost is at most $2\|h\|^2$ using $\|M_\tau\|\le s(\infty)$. Thus the actual weighted output norm is at most $291\|h\|^2<400\|h\|^2$. Coordinatewise division by $\sqrt{s(n)}$, set to zero when $s(n)=0$, factors $M_\tau=D_s^{1/2}X$ with $\|X\|\le20$, proving~\eqref{eq:diagonal}.

Expand $F(z)u=\sum_jz^j\langle u,a_j\rangle$, with inner product linear in its first variable. Radiality of $\|F\|^2$ forces $\langle a_j,a_k\rangle=0$ for $j\ne k$: for each nonzero angular Fourier mode the power series in $r^2$, after removing its initial radial factor, vanishes identically. Norm convergence on compact disks justifies these coefficient comparisons. With $w_j=\|a_j\|^2$, Parseval gives $\sum w_j\le1$ and
\[
 \|M_F^*h\|^2=\sum_{i\ge0}\left\|\sum_{j\ge0}h_{i+j}a_j\right\|^2
 =\sum_ns(n)|h_n|^2.
\]
Indeed for a polynomial $h=\sum_n h_n z^n$, the $i$th vector coefficient of $M_F^*h$ is $\sum_j h_{i+j}a_j$ (the reproducing inner product on monomials gives this coefficient formula). By the already established pairwise orthogonality its squared norm is $\sum_j|h_{i+j}|^2w_j$. Thus summing over $i$ and setting $n=i+j$ yields exactly $\sum_n |h_n|^2\sum_{j\le n}w_j=\sum_ns(n)|h_n|^2$. The sums are nonnegative and the right side is at most $\|h\|^2$, so the formula extends by density. Therefore $M_FM_F^*=D_s$. The Leech factorization theorem, in the Hilbert-space form stated in Hartz--Wick~\cite[Theorem~2.2]{HW}, converts~\eqref{eq:diagonal} into an actual bounded analytic $G$ with norm at most twenty.

More generally, if a common profile satisfies
\[
 M_FM_F^*\ge cD_s,\qquad\|F(z)\|^2\le K A(|z|),
\]
then $|\tau|\le\|F\|^2$ gives $\|G\|_\infty\le20K/\sqrt c$. A sufficient condition is the two-sided coefficient Riesz inequality
\[
 c\sum_j\|a_j\|^2|u_j|^2\le\left\|\sum_ju_ja_j\right\|^2
 \le K\sum_j\|a_j\|^2|u_j|^2.
\]
Apply its upper side to $u_j=\bar z^j$ and its lower side separately to every actual coefficient tail $(h_{i+j})_j$. This proves both required gates. A common bounded analytic factor $h$ is allowed: $\tau/h^2$ extends across its zeros, solve the underlying row problem and multiply the solution by $h$. The norm acquires $\|h\|_\infty$.

To see uniform power sharpness, fix $0<q<2$. Choose an integer $N$ with $\alpha=(N-1)/N\in[0,q]$ and $\alpha>q-1$; take $N=1$ if $q<1$. For $0<\delta<1$ let
\[
 F_\delta(z)=\frac{(\delta,z^N)}{\sqrt{1+\delta^2}},\qquad
 \tau_\delta(z)=\frac{\delta^{q-\alpha}z^{N-1}}{(1+\delta^2)^{q/2}}.
\]
The inequality $t^\alpha\le(1+t^2)^{q/2}$ for $t\ge0$ proves $|\tau_\delta|\le\|F_\delta\|^q$. In every solution, the degree $N-1$ coefficient of the first component equals
$(1+\delta^2)^{(1-q)/2}\delta^{q-\alpha-1}$, which diverges as $\delta\downarrow0$. Cauchy's coefficient bound forces the solution norm to diverge. For $q\ge2$, the quadratic theorem applies since $\|F\|\le1$. This concerns a uniform bound over rows, not nonmembership for an individual radial row.
\end{proof}

\subsection{Compressed multiplication and profile-layer details}
For a polynomial \(h\) with coefficients \(h_k\) and a multiplier \(\tau(z)=\sum_{\ell\ge0}t_\ell z^\ell\), the compressed \(j,k\) matrix coefficient is \(t_{j-k}\) for \(0\le k\le j\le n\), and zero otherwise. Under the two-sided dilation conjugation it becomes
\[
 r^{-j}\,(t_{j-k}r^{j-k})\,r^k=t_{j-k}.
\]
This proves the exact compression formula for all finite \(n\); outputs of degree at most \(n\) use only inputs of degree at most \(n\). As \(\|R_r^{-1}P_n\|=r^{-n}\), \(\|P_n R_r\|\le1\), and multiplication by the dilated symbol has norm at most \(A(r)\), the compression estimate indeed concerns the full operator \(P_nM_\tau\).
For the mass-layer estimate let \(u=r^n\). In the first split, indices \(j\le\lfloor n/2\rfloor\) cost at most \(a\); \(\lfloor n/2\rfloor<j\le n\) have \(r^{2j}\le u\) and cost at most \(su\); and \(j>n\) cost at most \(u^2\sum_jw_j\le u^2\). For the second split, the ranges \(j\le n\), \(n<j\le2n\), \(j>2n\) cost respectively \(s,bu^2,u^4\). At the first selected \(u=\sqrt a\),
\(A(r)\le2a+s\sqrt a\le3s\). At the second selected \(u=\min(s^{1/4},\sqrt{s/b})\), one has \(bu^2\le s\), \(u^4\le s\), so again \(A(r)\le3s\). The boundary choices \(u\to0,1\) are interpreted through limits of the compression inequality, and preserve the resulting bounds.
 
For the unbounded layer \(J_m\), the total mass \(s_\infty=\lim_ns(n)\) satisfies \(s_\infty\le2^{-m}\) and \(s(n)>2^{-m-1}\ge s_\infty/2\) for all \(n\in J_m\). Therefore its weighted output norm is at most
\[
 \sum_{n\in J_m}\frac{|(M_\tau h)_n|^2}{s(n)}
 \le \frac{2}{s_\infty}\|M_\tau h\|^2
 \le 2s_\infty\|h\|^2.
\]
This also applies if the profile terminates in a constant positive plateau. A layer with endpoint \(n=0\) contributes at most \(s(0)\|h\|^2\), because \(|t_0|\le A(0)=s(0)\). Together with the finite layers, this directly makes the coordinatewise dividing operator bounded on all of \(H^2\). It is not necessary to assume the diagonal \(D_s\) has a bounded inverse.

\section{Independent radial output blocks}\label{sec:matrix}
Let $F=\bigoplus_{i=1}^mF_i:E=\bigoplus_iE_i\to\C^m$, where each row has radial squared norm
$A_i(r)=\sum_jw_{i,j}r^{2j}$ and norm at most one. Put $A=FF^*=\operatorname{diag}(A_i)$. Let $\tau:\D\to\mathcal B(U,\C^m)$ be analytic.
\begin{theorem}\label{thm:matrix}
For fixed $p\ge2$, the pointwise inequality $\tau\tau^*\le A^p$ implies an analytic factorization $FG=\tau$ with
\[
 \|G\|_\infty\le C_p m^{1/(2(p-1))}.
\]
This power is necessary even for $U=\C$ and two monomial generators in every row. If all radial profiles $A_i$ coincide, the bound is instead twenty, with arbitrary Hilbert output multiplicity.
\end{theorem}
\begin{proof}
Put $s_i(n)=\sum_{j\le n}w_{i,j}$ and $D=\bigoplus_iD_{s_i}=M_FM_F^*$. Fix $0<\theta\le1$. For the same input $h\in H^2(U)$, the output energy where $s_i(n)\ge\theta$ costs at most $\theta^{-1}\|h\|^2$, because $\|M_\tau\|\le1$.
For the remaining coordinates apply the preceding mass-layer proof to each output row. Its finite compression is bounded by $r^{-n}A_i(r)^{p/2}$. Both radii used in~\eqref{eq:twobounds} have $A_i(r)\le3s_i(n)$. Hence the squared compression divided by $s=s_i(n)$ is bounded by
\[
 (3s)^{p-2}\,9\{\min(a/s,b)+\sqrt s\}.
\]
A mass layer intersecting $s_i(n)<\theta$ has endpoint mass at most $2\theta$; the same holds for its total mass if it is unbounded. The already proved bracket summation, including the zero-degree and unbounded layers, gives total low-mass cost at most $C_p\theta^{p-2}\|h\|^2$ for each row. Thus
\[
 \sum_{i,n:s_i(n)>0}\frac{|(M_\tau h)_{i,n}|^2}{s_i(n)}
 \le[\theta^{-1}+C_pm\theta^{p-2}]\|h\|^2.
\]
Zero-mass coordinates vanish by Cauchy's estimate. Choose $\theta=m^{-1/(p-1)}$, factor through $D^{1/2}$ and apply Leech's theorem. If all profiles coincide, the entire layer argument applies to the vector-valued output at once, with no sum over rows, giving the constant twenty.

For sharpness let $m\ge2$, $\delta=m^{-1/(2(p-1))}$, $L_0=\log(1/\delta)$. Choose integers $N_i\ge2$ such that $x_i=L_0/N_i\le1/4$, $x_{i+1}<x_i/2$,
\[
 N_ix_{i+1}\le1/4,\qquad N_{i+1}x_i\ge L_0+i+1.
\]
Arbitrarily increasing $N_{i+1}$ meets these constraints. Define
\[
 F_i(z)=\frac{(\delta,z^{N_i})}{\sqrt{1+\delta^2}},\quad
 \alpha_i=1-1/N_i,\quad
 \tau_i^0(z)=\frac{\delta^{p-\alpha_i}z^{N_i-1}}{(1+\delta^2)^{p/2}}.
\]
For $r=e^{-x}$ and $t_i=e^{L_0-N_ix}$ the normalized ratio is
\[
 \frac{|\tau_i^0(z)|}{A_i(r)^{p/2}}
 =\frac{t_i^{\alpha_i}}{(1+t_i^2)^{p/2}}\le1.
\]
If $x_{k+1}\le x\le x_k$, only $i=k,k+1$ can be near their peaks. For $i\le k-1$, $N_ix\le1/4$, so the squared ratio is at most $C_p\delta^{2(p-1)}$; summed over $m$ indices it is at most $C_p$. For $i\ge k+2$, $N_ix\ge L_0+i$ and $t_i\le e^{-i}$, so its square is at most $e^{-i}$ since $\alpha_i\ge1/2$. The two endpoint regions are handled by one near term and the same tails. A fixed $c_p>0$ therefore gives
\[
 \sum_i\frac{|c_p\tau_i^0|^2}{A_i^p}\le1.
\]
For every $v\in\C^m$ at a fixed disk point, weighted Cauchy--Schwarz yields
\[
 |\langle v,\tau\rangle|^2
 =\left|\sum_i\overline{v_i} A_i^{p/2}\frac{\tau_i}{A_i^{p/2}}\right|^2
 \le\left(\sum_i|v_i|^2 A_i^p\right)\left(\sum_i\frac{|\tau_i|^2}{A_i^p}\right)
 \le\langle A^p v,v\rangle.
\]
This proves the genuine matrix order $\tau\tau^*\le A^p$, for $\tau=c_p\tau^0$, not just its diagonal consequences.

In every solution, the degree $N_i-1$ coefficient of the first component of block $i$ is
\[
 c_p(1+\delta^2)^{(1-p)/2}\delta^{p-\alpha_i-1}
 =c_p(1+\delta^2)^{(1-p)/2}\delta^{p-2}e^{-x_i}
 \ge c'_p\delta^{p-2}.
\]
These are orthogonal output coordinates of the same analytic vector. Parseval gives
$\|G\|_\infty\ge\|G\|_{H^2}\ge c'_p\sqrt m\delta^{p-2}=c'_pm^{1/(2(p-1))}$.
The case $m=1$ follows from fixed data.
\end{proof}

\begin{proposition}\label{prop:infinite}
For every bounded nonincreasing $\psi$ strictly positive at finite arguments, there are countably many normalized two-monomial row blocks $F_i$, forming a bounded analytic operator $F$, and a bounded analytic column $\tau$, such that
\[
 \tau\tau^*\le[A\psi(\log A^{-1})]^2,\qquad A=FF^*,
\]
but no analytic $H^2(E)$ solution of $FG=\tau$ exists. The functional calculus is diagonal. This includes strictly positive integrable $\psi$.
\end{proposition}
\begin{proof}
List each positive integer $j$ exactly $m_j=\lceil\psi(2j+1)^{-2}\rceil$ times as a nondecreasing sequence $L_i$. Put $q_i=\psi(2L_i+1)$ and $\delta_i=e^{-L_i}$. Then
\[
 \sum_iq_i^2=\infty,\qquad
 \sum_i\delta_i^2q_i^2\le\sum_{j\ge1}e^{-2j}(1+\|\psi\|_\infty^2)<\infty.
\]
Choose $N_i\ge2$ recursively so that $x_i=L_i/N_i\le1/4$, $x_{i+1}<x_i/2$, $N_ix_{i+1}\le1/4$ and $N_{i+1}x_i\ge L_{i+1}+i+1$. Define
\[
 F_i=\frac{(\delta_i,z^{N_i})}{\sqrt{1+\delta_i^2}},\quad
 \alpha_i=1-1/N_i,\quad
 \tau_i^0=\frac{\delta_i^{2-\alpha_i}q_i z^{N_i-1}}{1+\delta_i^2}.
\]
The direct sum $F$ is operator-norm analytic: its high-degree tails vanish uniformly on every compact disk; the constant diagonal part is bounded. The target column is bounded and norm-analytic by the summability above.

Since $\log(1/A_i)\le2L_i+1$, monotonicity gives $\psi(\log(1/A_i))\ge q_i$. With $r=e^{-x}$ and $t_i=e^{L_i-N_ix}$,
\[
 \frac{|\tau_i^0|}{A_i\psi(\log(1/A_i))}
 \le\frac{t_i^{\alpha_i}}{1+t_i^2}\le1.
\]
For $x_{k+1}\le x\le x_k$ the late terms $i\ge k+2$ have squared ratio at most $e^{-i}$. For $i\le k-1$, $N_ix\le1/4$ and $A_i>e^{-1}$, so the squared ratio is at most $e^2\delta_i^2q_i^2/\psi(1)^2$. There are at most two near terms. The endpoint region $x\ge x_1$ uses only one, and $x_i\downarrow0$ covers all $x>0$. At $r=0$ the target is zero. Thus a single $c_\psi>0$ makes the sum of all normalized squares at most one. Cauchy--Schwarz first on finitely supported vectors and then by density proves the matrix order for $\tau=c_\psi\tau^0$ without assuming a bounded inverse of $A$.

Every solution must have the degree $N_i-1$ coefficient in its first block coordinate equal to
\[
 c_\psi(1+\delta_i^2)^{-1/2}e^{-x_i}q_i\ge c'_\psi q_i.
\]
The sum of these squared coefficients is infinite, contradicting the $H^2(E)$ norm. This is an independent-output obstruction, not a scalar-row counterexample to Treil's integrable theorem.
\end{proof}

\enlargethispage{3\baselineskip}

\subsection{Verification of the algebraic reductions}
The supplementary scripts in the source archive test the following exact reductions. On a circle \(r=e^{-t}\), write \(v=t/L\); then the logarithmic monomial modulus divided by \(L\) is the rational quantity
\(-i/2-n_i v\). Neighboring crossing times, ring inequalities and Rouch\'e counts are therefore checked without evaluations of exponential functions. The ring degree sum is \(\sum_{j\ {\rm even}}(n_{j-1}-n_{j+1})=n_1\), and the translation budgets use the finite geometric sums of \(2^{-\ell-2}\) and \(2^{-\ell-4}\). In the radial replay, the diagonal weight sums are rational; summing \(\sum_{r\ge0}\min(2^{1-r},2^{-k})\) uses its exact split at \(r=k+2\). The matrix replay checks the rational peak allocation inequalities \(N_i x_{i+1}\le1/4\), \(N_{i+1}x_i\ge L_{i+1}+i+1\), as well as the exponent identity
\(p-\alpha_i-1=p-2+1/N_i\).
The files \texttt{replay.py}, \texttt{independent-ring-glue-replay.py}, \texttt{radial-row-replay.py}, and \texttt{matrix-receiver-replay.py} contain these reproducible finite arithmetic checks. Their recorded outputs are preserved alongside the scripts. In particular the first reports \(115{,}388\) finite tests and checks profile cliff suppression up to \(10{,}000\) binary bits; this is distinct from the proof above, which chooses \(R\) in terms of arbitrary positive \(b_*\), proves the actual analytic product convergence, and establishes the divergent-profile conclusion without discretizing \(\psi\).

\section*{Code availability}
The associated Lean formalization project is available at
\href{https://github.com/alizeisnotalice/PTZ-Lean}{github.com/alizeisnotalice/PTZ-Lean}.
The repository contains formalization work; the argument below uses the analytic proof and cited theorems. A build of the associated certificate or assembly layer is not a certification of the full analytic statement.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, proof development, computational checking, literature verification, editing, and \LaTeX{} typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{Treil07} S. Treil, \emph{The problem of ideals of $H^\infty$: beyond the exponent $3/2$}, J. Funct. Anal. \textbf{253} (2007), no.~1, 220--240. \href{https://arxiv.org/abs/math/0702806v1}{arXiv:math/0702806v1}; \href{https://doi.org/10.1016/j.jfa0.2007.07.018}{doi:10.1016/j.jfa0.2007.07.018}.
\bibitem{Treil02} S. Treil, \emph{Estimates in the Corona Theorem and ideals of $H^\infty$: a problem of T. Wolff}, J. Anal. Math. \textbf{87} (2002), 481--495. \href{https://www.math.brown.edu/streil/papers/ideals/ide.pdf}{Author manuscript}.
\bibitem{HW} M. Hartz and B. D. Wick, \emph{Ideal membership in $H^\infty$: Toeplitz corona approach}, Integral Equations Operator Theory \textbf{90} (2018), no.~6, Paper No.~66. \href{https://doi.org/10.1007/s00020-018-2488-9}{doi:10.1007/s00020-018-2488-9}; \href{https://arxiv.org/abs/1709.07939v2}{arXiv:1709.07939v2}.
\end{thebibliography}
\end{document}